\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[unicode,hidelinks,breaklinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Hg}{\operatorname{Hg}}
\title{Correspondences split plane Jacobians from the cokernel of ordinary restriction
on punctured local schemes}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{11 December 2026}
\hypersetup{pdftitle={Correspondences split plane Jacobians from the cokernel of ordinary restriction on punctured local schemes},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
Let \(C\) be any smooth complex plane curve of degree at least four.
For every \(r\ge2\) and \(N\ge2r+1\), we construct an \(N\)-dimensional
strictly henselian normal local domain with regular puncture and a
regular punctured principal divisor. Its restriction cokernel on
algebraically trivial codimension-\(r\) cycles contains \(J(C)(\C)\)
as an integral direct summand. The section uses divisors from pairs of
skew lines on quartic surfaces. The retraction comes from an integral
correspondence on the exceptional divisor and respects endpoint
differences on the fixed products with parameter curves. The
first-order obstruction uses Favale and Pirola's theorem on the
variation of each smooth plane curve. At the boundary \(N=2r+1\)
a join construction also works over algebraically closed fields of
arbitrary characteristic when the plane degree is invertible.
In lower dimensions the two joins split a quotient of the hypersurface
Chow group in each positive codimension, with an explicit term pulled
back from the parameter.
The question is Grothendieck's local Lefschetz question for algebraic
cycles. The quartic surfaces rest on Brevik and Nollet's Picard groups
of quartics through two skew lines and on Zarhin's Hodge groups of K3
surfaces; the joins take their shape from the split hypersurfaces of
Shioda and Katsura.
\end{abstract}

\section{Ordinary restriction}
Write \(A^r(U)\) for the subgroup of \(\CH^r(U)\) generated by
\(\Gamma_p-\Gamma_q\), where \(p,q\) are points of a smooth connected
projective curve \(P\) over the algebraically closed ground field and
\(\Gamma\in\CH^r(U\times P)\). Fibres are refined intersections.
Completing a parameter curve and closing a cycle on the same product
gives the equivalent definition using smooth connected curves. For
a strictly henselian local ring \(R\) and \(f\) in its maximal ideal,
write \(X\) for the puncture of \(\Spec R\) and \(Y=V(f)\cap X\).
This is the ordinary restriction on the algebraically trivial
subgroups in Grothendieck's local Lefschetz question
\cite[physical scans 106--109]{Groth}.
\begin{theorem}\label{high}
Let \(C\subset\PP^2_\C\) be smooth of degree \(e\ge4\).
For \(r\ge2\) and \(N\ge2r+1\) there is an excellent normal strictly
henselian complex local domain of dimension \(N\), with regular
\(X\) and regular punctured principal divisor \(Y\), for which there
are homomorphisms
\[
 J(C)(\C)\xrightarrow{\ \theta\ }
    A^r(Y)/\operatorname{res} A^r(X)
 \xrightarrow{\ \rho\ }J(C)(\C),\qquad \rho\theta=1 .
\]
The two maps are given by algebraic operations on cycles. In
particular they split the prescribed Jacobian on torsion points as well.
More generally there are maps from and back to \(J(C)(\C)^{2^{r-1}}\)
whose composite, in integral bases of the correspondences, is diagonal
with entries \(20^j\) of multiplicity \(\binom{r-1}{j}\) for
\(0\le j\le r-1\). Thus the cokernel maps onto that product
integrally, with a section after inverting \(10\).
\end{theorem}
If a pair of correspondences has composite \([n]\) on an abelian
variety, \(n\ne0\), its forward image on algebraically closed points
already gives an abstract direct summand: its kernel is finite,
its image is divisible, and an isogeny preserves the rational rank
and the primary coranks of the group of points. The correspondences
of Theorem~\ref{high} give the identity on the prescribed Jacobian
itself, including at the primes dividing the degree of the plane
model.
The obstruction used to exclude source families is infinitesimal.
To define the target map integrally we must also control the
intersection of any exceptional boundary cycle. Its cohomologically
trivial part is detected by functoriality of the integral Abel--Jacobi
map. Two skew lines then give intersection number one in absolute
value. These three steps involve different cycle groups.

\section{Two lines on a quartic}
Fix \(s=r-1\). Choose smooth quartic K3 surfaces \(W_i\), each with
ordered skew lines \(D_i,E_i\). Put \(H_i=c_1(\OO_{W_i}(1))\).
The three classes have intersection matrix
\[
 \begin{pmatrix}4&1&1\\1&-2&0\\1&0&-2\end{pmatrix}.
\]
Such quartics exist. A Fermat quartic contains two skew lines
\(w_1=\lambda w_0,\ w_3=\mu w_2\) with both fourth roots
of \(-1\) changed between the two lines.
Write \(T_i\) for the orthogonal complement of the three classes
in \(H^2(W_i,\Q)\).
\begin{lemma}\label{period}
The \(W_i\) may be chosen so that their rational N\'eron--Severi
groups are exactly the indicated three-spaces. The joint Hodge group
on \(\bigoplus_i T_i\oplus H^1(C,\Q)\) is
\(\prod_i\SO(T_i)\times\Hg(H^1(C,\Q))\).
In \(\bigotimes_i H^2(W_i,\Q)\otimes H^1(C,\Q)\), the largest
sub-Hodge structure of level at most one is
\(\bigotimes_i\NS(W_i)_\Q\otimes H^1(C,\Q)\).
\end{lemma}
\begin{proof}
Brevik and Nollet already give the integral Picard group of a very
general quartic through two fixed skew lines \cite[Th.~1.1, arXiv
p.~2]{BNbase}. The two ideals of linear forms generate their product
in degree two, and a quadric contains the union, verifying their
base-locus hypotheses. To impose the joint condition with the given
curve, use marked deformations preserving the three classes. The local
period theorem and the description of line-bundle deformations by
orthogonal hyperplanes give an open set in the period domain of
the rank-\(19\) space \(T_i\), of signature \((2,17)\)
\cite[Ch.~6, Prop.~2.8 and \S2.4, pp.~107--108]{Huy}.
Very ampleness remains open. A class of square \(-2\) and hyperplane
degree one stays effective by Riemann--Roch and is represented by a
line. The lines stay disjoint because they are distinct and have
intersection zero.

For a single K3-type Hodge structure with endomorphism field
\(\Q\), Zarhin identifies its Hodge group with the special
orthogonal group \cite[Th.~2.2.1 and Ex.~2.2.3, p.~211]{Zarhin}.
Here the periods may be chosen independently even of the given curve.
In a product of marked period disks the Hodge circle acts by a
rotation through twice the argument on the positive two-plane of
each \(T_i\) and fixes its orthogonal complement. On \(H^1(C)\)
the circle is fixed. The Hodge group is the smallest rational
algebraic group containing this circle. There are only countably
many rational algebraic subgroups of the displayed product. For any
one of them, containment of the circle is a closed real analytic
condition on the periods, obtained by imposing its polynomial
equations on the rotations. If it holds on an open set it holds
throughout the product of the connected period domains.

Such a subgroup contains every \(\SO(T_i)\). Indeed, hold all other
periods fixed and divide two simultaneous rotations with the same
argument. The resulting element is the identity off \(T_i\).
The closed subgroup generated by all such differences is normal
in the real identity component \(\SO^+(2,17)\), by conjugating the
positive two-planes. It contains a nonconstant path from the
identity, obtained by moving a plane for a fixed rotation with
angle different from \(0,\pi\). Its Lie algebra is a nonzero ideal
in the simple real Lie algebra \(\mathfrak{so}(2,17)\). It contains
the identity component and hence its Zariski closure \(\SO(T_i)\).
Removing these factors leaves the fixed curve circle, whose rational
closure as an algebraic group is its Hodge group. Baire's theorem
now gives a tuple with the stated joint group. In particular no
rational vector of \(T_i\) is of type \((1,1)\).

In the expansion by \(\NS(W_i)_\Q\oplus T_i\), a tensor of
\(t>0\) different standard orthogonal representations is absolutely
irreducible for their product. Its tensor with a simple rational
summand of \(H^1(C)\) is rationally simple for the joint product:
over an algebraic closure, the absolutely irreducible first tensor
has full endomorphism algebra generated by its group, so an invariant
subspace is its tensor with a subspace of the second factor.
This description descends to \(\Q\). That rational curve summand
has both Hodge types by complex conjugation. With the Tate factors
from the other \(s-t\) surfaces, the tensor has level \(2t+1\).
Semisimplicity of polarizable rational Hodge structures
\cite[Lemme~(4.2.3)]{DeligneHII} gives the
last assertion.
\end{proof}

Set \(\tau_i=4[D_i]-H_i\) and \(\epsilon_i=4[E_i]-H_i\).
Their classes span \(\NS(W_i)_\Q/\Q H_i\). We will pair with
\(\tau=\prod_i\tau_i\). The three intersections used below are
\[
       \deg(\tau_i H_i)=0,\qquad
       \deg(\tau_i D_i)=-9,\qquad \deg(\tau_i E_i)=-1.
\]
\begin{lemma}\label{two}
Let \(W,D,E,H\) be any of these quartics. Multiplication by a
linear form \(w\) sends \(H^1(\Omega^1_W)\) to
\(H^1(\Omega^1_W(1))\) and kills \(H\).
There are \(w,v\) for which \(w\tau,v\tau,w\epsilon,v\epsilon\)
are linearly independent on this one surface.
\end{lemma}
\begin{proof}
Let \(\mathcal R=\C[w_0,\ldots,w_3]/(\partial F_W)\).
The normal and Euler sequences give \(H^1(T_W(-1))=\mathcal R_3\)
and the polarized subspace of \(H^1(T_W)\) is \(\mathcal R_4\).
For the first identity the Euler sequence restricts in twist \(-1\):
the dual of \(H^2(\OO_W(-1))\to H^2(\OO_W)^{4}\) is the
coordinate isomorphism. The normal boundary thus has precisely
the four cubic partials as its kernel. In twist zero, linear
ambient vector fields give their linear multiples and the image
of the normal boundary is the polarized space of dimension \(19\).
The annihilator for Serre duality is \(\C H\), since the hyperplane
bundle extends in the embedded deformation and \(H^2=4\).
Under these dual identifications multiplication is
\(\mathcal R_4^\vee\to\mathcal R_3^\vee,\ u\mapsto(g\mapsto u(wg))\).

Write the quartic equation as \(F=l_1q_1+l_2q_2\) for the line
\(D=(l_1=l_2=0)\). Dan's complete-intersection period ideal
\cite[Prop.~2.14]{Dan} has generators \(l_1,l_2,q_1,q_2\) in
the Jacobian ring. Movasati and Sert\"oz identify its linear
part with \(I(D)_1\) \cite[Prop.~2.5, Cor.~2.7 and Ex.~2.8,
arXiv pp.~5--6]{MS}. Thus the kernel of \(w\mapsto w u_D\)
is exactly \(I(D)_1\); the primitive class \(4D-H\) scales the
line functional by four. The degree-four ideal of \(D\) annihilates
this functional, and the same statements hold for \(E\).
Every functional \(w u_D\) on cubics annihilates the degree-three
ideal of \(D\), and every \(w u_E\) annihilates that of \(E\).
These two annihilators have zero intersection, since the linear
ideals of skew lines together span all linear forms. Choose two
forms restricting independently to both lines. Their images give
the four claimed independent vectors.
\end{proof}

\section{The incidence divisor and the local pair}
Set \(m=N-2r\ge1,\ S=(\prod_i W_i)\times C,\ V=\PP^m\times S\).
Write \(h=c_1(\OO_{\PP^m}(1))\) and
\(a=\sum_i H_i+c_1(\OO_C(1))\).
On \(S\) let \(M=(\boxtimes_i\OO_{W_i}(1))\boxtimes\OO_C(1)\),
and put \(L=\OO_{\PP^m}(1)\boxtimes M\) on \(V\).
Write \(F\) for the equation of \(C\). Choose a degree-\(e\)
polynomial \(G\) giving an embedded deformation
\(\xi_G\in H^1(C,T_C)\) for which
\[
 H^0(C,K_C)\xrightarrow{\ \xi_G\smile-\ }H^1(C,\OO_C)
\]
is an isomorphism. This is Favale--Pirola's theorem for each smooth
plane curve \cite[Th.~3.1]{FP}, applied at the prescribed \(C\).

\begin{lemma}\label{rank}
One can choose \(m+1\) sections \(s_j\) of \(M\), with transverse
or empty common zero scheme, so that \(\ell=\sum x_js_j\) has
the following property. Multiply the curve deformation by \(\ell\)
and contract on \(H^0(K_C)\). The resulting map on
\[
  \bigotimes_i \langle\tau_i,\epsilon_i\rangle_\C
           \otimes H^0(C,K_C)
\]
is injective into
\[
 H^0(\PP^m,\OO(1))\otimes
 \bigotimes_i H^1(W_i,\Omega^1_{W_i}(1))
                    \otimes H^1(C,\OO_C(1)).
\]
\end{lemma}
\begin{proof}
For plane coordinates \(z_0,z_1,z_2\), the three maps
\(\mu_j:H^1(\OO_C)\to H^1(\OO_C(1))\) given by multiplication by
\(z_j\) have joint kernel zero. Dually the \(z_j H^0(K_C(-1))\)
span \(H^0(K_C)\), since \(K_C=\OO_C(e-3)\) and all polynomials
of degree \(e-3\ge1\) are sums of variables times polynomials of
degree \(e-4\). Thus the maps \(\mu_j\xi_G\) are jointly injective.

Choose \(w,v\) on the first surface as in Lemma~\ref{two}, and
forms \(w_i\) on the others inducing injections on their two-spaces.
Temporarily use the sections
\[
  (w z_0+v z_1)\prod_{i>1}w_i,\qquad
       w z_2\prod_{i>1}w_i,\qquad 0,\ldots,0.
\]
On the tensor basis of the \(2^s\)-dimensional primitive space,
multiplication by \(w\prod_{i>1}w_i\) and
\(v\prod_{i>1}w_i\) has independent images, by the four-vector
independence on the first factor and the injections on the others.
In the \(x_0\)-coefficient one can therefore read separately the
images for \(z_0,z_1\) of every curve component. The
\(x_1\)-coefficient reads the one for \(z_2\). This proves injectivity
at that tuple, also for \(m=1\). It is an open rank condition.
Repeated Bertini gives a nonempty open set having transverse or empty
common zero scheme, since \(M\) is very ample. Intersect the two opens
in their irreducible affine parameter space.
\end{proof}

Write \(B=\PP^m\times\prod_i W_i\times\PP^2\). Extend \(L\) to \(B\)
by the same external product of hyperplane bundles and lift \(\ell\)
using its linear forms. With \(t\) the tautological vector, form the
following hypersurface in the total space of \(L^{-1}\) over \(B\):
\[
                        F+t\ell G=0 .
\]
This is an equation with values in the plane bundle \(\OO(e)\).
Its zero section is \(V\), with normal bundle \(L^{-1}|_V\), and
\(dF\ne0\) along \(C\) makes the hypersurface smooth near \(V\).
Where \(\ell G\ne0\) it is a graph. The locus \(F=\ell G=0\) has
codimension at least two in \(B\), since neither \(\ell\) nor \(G\)
vanishes identically on \(V\). It contributes no extra component,
and the Cartier hypersurface is generically reduced and
Cohen--Macaulay, hence integral.

Contract the zero section of the total line bundle to the vertex
of the cone on \(B\) for the Segre embedding. The contraction is
projective, and an isomorphism off the zero section: the line bundle
is the incidence of a point with its direction. Its restriction to
the hypersurface has closed integral image. Remove the closed image
of the nonsmooth locus of the model, disjoint from the vertex, and
normalize the image. The smooth model factors through this finite
normalization. It maps onto it by properness and dominance. Thus
there is a single point over the vertex, because the connected \(V\)
surjects onto this finite set. Let \(R\) be the strict henselization
of the normalization at this point and \(\mathcal Z\) the model
pulled back to \(\Spec R\). Normality, excellence and the local
dimension \(m+2s+2=N\) follow from this construction. The local
ring is a domain and \(\mathcal Z\) is regular. The Segre coordinates
generate \((t)\) on the model, and every new normalization
function vanishing at the vertex vanishes along the reduced \(V\).
Thus the exceptional ideal is exactly \((t)\). Pointed \'etale
localization preserves its finite neighbourhoods here.

The section \(\ell\) gives a linear combination \(f=t\ell\) of
the Segre coordinates. The strict transform \(\mathcal D\) of its
zero locus comes from the line bundle on the smooth ample divisor
\(H=(\ell=0)\subset V\). Indeed setting \(\ell=0\) leaves \(F=0\),
including at the zero section. Off the common zeros of the \(s_j\),
one differentiates in the projective coordinates to see smoothness
of \(H\); at a common zero their independent differentials give it.
It is connected by weak Lefschetz \cite[Th.~1.1.4, p.~4]{Popa}.
The model \(\mathcal D\) is regular and meets \(V\) transversely along
\(H\). Thus \(Y=\mathcal D\setminus H\) and
\(X=\mathcal Z\setminus V\) are the required regular punctures.
Write \(p:H\to S\) and \(q=\pr_Cp\). We use the whole \(H\),
including the points over the common zeros of the sections.

\section{An integral map on the target}
Here \(A_C=c_1(\OO_C(1))\).
We allow \(\tau\) to be the external product of any chosen integral
divisor \(\tau_i'\) in the rational span of \(H_i,D_i,E_i\)
with \(\deg(\tau_i'H_i)=0\), one on each surface.
For \(c\in\CH^{s+1}(H)\) define
\[
           \Phi(c)=q_*(h^{m-1}p^*\tau\,c)\ \in\Pic(C).
\]
\begin{lemma}\label{boundary}
For every \(z\in\CH^s(H)\), one has \(\Phi((h+a)z)\in\Z A_C\).
\end{lemma}
\begin{proof}
Put \(\Theta(z)=\Phi((h+a)z)\). Integral weak Lefschetz \cite{Bott} for
the smooth ample \(H\) identifies its cohomology in degrees
\(2s\) and \(2s-1\) with that of \(V\), since
\(\dim H=m+2s>2s\). Integral K\"unneth has no torsion terms for
this product. In degree \(2s\) the curve factor has degree zero
or two. On each K3 the degrees are zero, two and four.
An even-degree rational Hodge class is a sum of products of
hyperplanes of \(\PP^m\), point classes, and divisor classes on
the K3 surfaces. To see this, any term with a transcendental
\(T_i\) has no invariants for its own orthogonal group, by
Lemma~\ref{period}. The integral representatives follow as well.
The full \(\NS(W_i)\) is a saturated sublattice by the Lefschetz
\((1,1)\)-theorem, so it admits a complement as an abelian group.
Tensoring these integral decompositions shows that the rational
span of the product classes intersects integral cohomology in
the sum of the corresponding integral tensor lattices. We use
the entire \(\NS(W_i)\), without an integral basis assumption on
our three displayed classes. Every integral Hodge class of degree
\(2s\) on \(H\) therefore has an integral algebraic lift from \(V\)
of this product form.

For such a lift \(\sum h^j z_j\), intersect in \(V\) with
\([H]=h+a\) and push down along \(\PP^m\). The formula, valid also
on cohomology, is
\[
 \Theta\big((\textstyle\sum h^jz_j)|_H\big)
        =\pr_{C,*}\big(\tau(2az_0+a^2z_1)\big).
\]
Indeed only the coefficient of \(h^m\) survives after multiplication
by \(h^{m-1}(h+a)^2\). For a product term already containing a
point on \(C\), the remaining codimension in \(z_0\) is \(s-1\)
and in \(z_1\) it is \(s-2\). Some K3 factor is missing. To pair
with \(\tau_i'\) it must receive an \(H_i\) from \(a\), and that
intersection has degree zero. If a surface already supplies a point,
its product with \(\tau_i'\) vanishes. For a term without a point on
\(C\), the only possible resulting divisor there is \(A_C\) from
\(a\), with an integer coefficient.

It remains to pass from the integral representative to the cycle
itself. The same operator is induced by the integral correspondence
obtained by pushing \(h^{m-1}(h+a)p^*\tau\) along the graph of \(q\)
in \(H\times C\). Its action
\(H^{2s-1}(H,\Z(s))\to H^1(C,\Z(1))\) vanishes. Lift to \(V\):
the odd degree is on \(C\), so a further factor \(A_C\) vanishes.
In the terms \(2az_0\) and \(a^2z_1\) there is again a missing
surface factor, whose required hyperplane pairs to zero. This applies
to all odd cohomology. The induced map of intermediate Jacobians
is therefore zero. Subtract the integral algebraic lift just
constructed from \(z\). The difference has zero integral class.
Functoriality for algebraic correspondences of the integral
Griffiths Abel--Jacobi map, and its identification with
\(\Pic^0(C)\) in codimension one on \(C\), show that the difference
has image zero under \(\Theta\), including torsion
\cite[introduction, p.~1]{ACMV}. The assertion follows.
\end{proof}

Choose \(L_0\in\Pic^1(C)\) with \(L_0^{\otimes e}\simeq\OO_C(1)\),
using surjectivity of \([e]\) on \(J(C)\).
For a cycle on \(Y\), take a closure on \(\mathcal D\), restrict
to \(H\), apply \(\Phi\), and replace the resulting line bundle
\(M'\) by \(M'\otimes L_0^{-\deg M'}\). Localization and
self-intersection show that changing the closure can add only an
element \(-(h+a)z\) before \(\Phi\): \(N_{H/\mathcal D}=L^{-1}|_H\).
Lemma~\ref{boundary} and normalization kill its image. This defines
a homomorphism \(\rho_\tau:\CH^r(Y)\to J(C)(\C)\).

For a cycle on \(Y\times P\) use one closure on \(\mathcal D\times P\)
and perform refined restriction and the proper pushforward to \(C\times
P\). The resulting line bundle has constant degree on \(C\).
Normalizing by that degree and restricting at \(p,q\) gives the two
values of \(\rho_\tau\); refined fibre maps commute with the proper
pushforwards, intersections and Gysin maps involved
\cite[\S\S1.7, 6.2 and 10.1]{Fulton}. All these operations can be
made on pointed \'etale finite-type models and passed to the limit.
A fixed cycle, its finitely many relations and the required vector
bundles descend to a single such model after shrinking. The parameter
is the ordinary product throughout.

\section{The obstruction on source families}
Let \(\Gamma\in\CH^r(X\times P)\). Close it on \(\mathcal Z\times P\)
and write its restriction to \(V\times P\) as
\(b=\sum h^j b_j,\ b_j\in\CH^{r-j}(S\times P)\).
The transverse intersection with \(\mathcal D\), followed by
\(\Phi\) over \(P\), gives the unnormalized line bundle of class
\[
      \pr_{C\times P,*}\big(\tau(b_0+a b_1)\big).
\]
This time one factor \(h+a\) comes from \([H]\), so only \(b_0\)
and \(ab_1\) survive the push down from \(\PP^m\).

The conormal sequence of \(V\) in \(\mathcal Z\) has kernel \(L\)
and class \(\kappa\in H^1(T_V\otimes L)\). For its product with \(P\)
the degree-\(r\) exterior sequence has kernel
\(L\otimes\Omega^{r-1}_{V\times P}\). Its connecting map on
Hodge cohomology is contraction and cup product with \(\kappa\):
local splittings differ by the derivations defining the conormal
extension. The Hodge class of \(b\) lifts through
\(\Omega^r_{\mathcal Z\times P}|_{V\times P}\). Indeed its closure
is rationally the degree-\(r\) Chern character of a virtual bundle
on a smooth finite-type model
\cite[Tags 0FEW and 0FEY]{Stacks}. The trace of the \(r\)-th power of
its Atiyah class divided by \(r!\) represents this character and
restricts before quotienting to \(\Omega^r_{V\times P}\)
\cite[\S2.3, proof of Th.~2.12, p.~318]{PTVV}. Its boundary is thus zero. This is a necessary
condition on cycles that extend.

The only varying factor in \(F+t\ell G\) is the curve. Modulo
\(t^2\) the normal boundary for \(F\) gives \(\ell\,\xi_G\)
(up to sign) in its curve-tangent summand. In a product expression
\(s_j=\sum w_{j,I}\,z_I\) this means multiplication by the surface
linear factors and cup product with \(z_I\xi_G\) on the curve.
Project the zero boundary to
\[
\begin{split}
 H^0(\PP^m,\OO(1))\ \otimes\
 \bigotimes_i H^1(W_i,\Omega^1_{W_i}(1))
 \ \otimes\ H^1(C,\OO_C(1))\ \otimes\ H^1(P,\OO_P).
\end{split}
\]
Its possible source is the component of \(b_0\) with one
\((1,1)\)-factor on each \(W_i\), and
\(H^0(C,K_C)\otimes H^1(P,\OO_P)\). A positive power of \(h\)
or a different number of forms on a surface cannot contribute,
since contraction acts only on \(C\). In rational cohomology the
mixed algebraic class gives a Hodge morphism from \(H^1(P)(-s)\)
to \(\bigotimes_i H^2(W_i)\otimes H^1(C)\). By Lemma~\ref{period}
its image lies in the product of the divisor spaces and \(H^1(C)\).
Any term containing an \(H_i\) dies under multiplication by the
linear forms of \(\ell\), by Lemma~\ref{two}. Lemma~\ref{rank}
therefore forces the full component in the tensor of the
two-dimensional primitive divisor spaces to vanish. Pairing \(b_0\)
with \(\tau\) kills all the remaining terms: each contains a
polarization on some surface. Complex conjugation gives the
vanishing of the other half of the mixed class. In \(ab_1\) the
curve degree of the mixed part is already one and the K3 degrees
sum to \(2s-2\), so the missing-factor argument of
Lemma~\ref{boundary} kills this term as well.

Consequently the line bundle on \(C\times P\) has zero rational
\(H^1(C)\otimes H^1(P)\) component. Its induced homomorphism
\(J(P)\to J(C)\) has zero action on \(H^1\), hence is zero on
complex points, including torsion. For example, on universal covers
a homomorphism is linear and its action on the full period lattice
determines it. After translation at a base point the map
\(P\to\Pic(C)\) factors through this homomorphism by the universal
property of the Jacobian \cite[Prop.~6.1, pp.~19--20]{Milne}. Thus
\(\rho_\tau\) kills every restricted endpoint difference. This
argument applies to any \(P\) over \(\C\) without a condition on
its field of definition.

\begin{proof}[Proof of Theorem~\ref{high}]
For divisors \(B_i=D_i\) or \(E_i\), pull their first Chern classes
to \(Y\) along \(Y\to H\to S\) and multiply by the pullback of a
class in \(\Pic^0(C)\). The resulting homomorphism \(\theta_B\)
has image in \(A^r(Y)\): pull back the Poincar\'e bundle over the
Jacobian and connect the given parameter points by projective curves.
Its composite with \(\rho_\tau\) is multiplication by
\(\prod_i\deg(\tau_i' B_i)\). Indeed the distinguished lift on the
strict transform restricts to the product on \(H\), and
\(p_*(h^{m-1})=1\) by \([H]=h+a\). For \(B_i=E_i\) and
\(\tau_i'=4D_i-H_i\) this scalar is \((-1)^s\). Changing the sign
of the section gives the first assertion.

For the simultaneous correspondences take \(H_i-4D_i,D_i-E_i\)
as pairings and \(D_i,E_i\) as divisors defining sections. On one
factor their matrix is
\(\left(\begin{smallmatrix}9&1\\-2&2\end{smallmatrix}\right)\).
It has determinant \(20\) and an entry \(1\), so its Smith normal
form is \(\operatorname{diag}(1,20)\). Across \(s\) factors the
matrix is the tensor power of this matrix. Tensoring the integral
basis changes gives the claimed multiplicities. Complex points of
a Jacobian are divisible, and each diagonal entry is invertible
over \(\Z[1/10]\).
\end{proof}

\section{An integral retraction from two joins}
A different construction at and below the boundary works over
an algebraically closed field \(k\). Let \(T=(G=0)\subset\PP^{d+1}\)
be smooth of dimension \(d\ge1\) and degree \(e\ge2\) invertible in
\(k\). Let \(s\ge0\), \(N=d+2s+2\), and write
\[
 V:\quad G(y)+\sum_{j=1}^s(a_j^e+b_j^e)=0
                 \quad\text{in }\PP^{d+2s+1}.
\]
It is smooth by the partial derivatives. In this section \(H,h\)
are the hyperplane classes of \(V,T\), respectively.
Let \(Y\) be the strict-local punctured affine cone on \(V\). It is
a regular punctured principal divisor in the regular punctured
spectrum \(X\) of the strict henselization of affine \(N\)-space
at the origin.

For \(P\) smooth and projective, put \(T_P=T\times P\) and
\(v:T_P\to P\). Use corresponding subscripts for the other products.
The shape of the construction comes from the split hypersurfaces
of Shioda and Katsura \cite[Th.~1.7 and Rem.~1.10]{SKjoin} and
Shioda's inductive cycle maps on Fermat varieties
\cite[Th.~II(c2), p.~178]{Shjoin}. Duque Franco and Villaflor
Loyola compute periods of projective joins \cite[Ths.~1.2 and
3.1]{DV}. Fulton's projective-bundle and blowup formulas
\cite[Prop.~3.1, Th.~3.3 and Prop.~6.7]{Fulton} give integral
decompositions, also on products in Jiang's formulation
\cite[Ths.~2.4 and 2.8]{Jiang}.
Here the two joins must also descend through the exceptional
divisor on the punctured product.
\begin{theorem}\label{join}
For \(1\le b\le d\) and \(s>0\), there is an integral retraction
\[
 \frac{\CH^b(T_P)}{h\CH^{b-1}(T_P)+v^*\CH^b(P)}
   \ \lhook\joinrel\longrightarrow\ \CH^{b+s}(Y_P)
   \longrightarrow
 \frac{\CH^b(T_P)}{h\CH^{b-1}(T_P)+v^*\CH^b(P)}.
\]
It commutes with refined restriction to smooth parameter points.
For \(s=0\) one may omit \(v^*\CH^b(P)\) from the denominator.
At \(P=\Spec k\), the section and retraction carry algebraically
trivial cycles and give a direct summand in the cokernel of ordinary
restriction from \(X\). For \(b=d,\ d=1,\ N=2r+1,\ r=s+1\),
this summand on the ordinary subgroup is \(J(T)(k)\), integrally,
including its \(e\)-primary torsion.
\end{theorem}
\begin{proof}
For \(s>0\), choose two distinct roots \(\lambda_0,\lambda_1\) of
\(\lambda^e=-1\). On the \(\nu\)-th join impose
\(a_j=\lambda_\nu b_j\) and \(y\in kt\) at \(t\in T\).
Its incidence in \(T\times V\) is the bundle of lines
\[
 I_\nu=\PP_T(\OO_T(-1)\oplus\OO_T^s)
       \xrightarrow{\ p_\nu\ }T,\qquad j_\nu:I_\nu\to V .
\]
Write \(\Gamma_\nu\) for the corresponding cycle. In the composition
\({}^t\Gamma_1\Gamma_0\), all the paired coordinates must vanish.
Then \(y\ne0\) and both parameters equal \(y\in T\).
The two sets of \(s\) paired normal directions on \(V\) are
complementary, by the distinct slopes. In smooth local coordinates
along \(T\) the two proportionality conditions identify the
parameters with \(y\). Thus the incidence intersection is transverse
and \({}^t\Gamma_1\Gamma_0=\Delta_T\) with coefficient one.
The identity persists after product with \(P\).

Let \(B_\nu\simeq\PP^{s-1}\) be the vertex of the projective join,
\(b_\nu:B_\nu\hookrightarrow V\) its inclusion and \(u:B_\nu\times
P\to P\) the projection. The inverse image of the vertex in \(I_\nu\)
is \(T\times B_\nu\), the divisor with class
\(\xi-p_\nu^*h\), where \(\xi=j_\nu^*H\). Indeed the tautological
line maps to the \(\OO_T(-1)\)-coordinate and its zero is this
divisor with multiplicity one. On products with \(P\), intersection
with the vertex gives the two identities
\begin{align*}
 {}^t\Gamma_{1*}(H\zeta)&=h\,p_{1*}j_1^*\zeta+
                      v^*u_*b_{1,P}^*\zeta ,
             &&\zeta\in\CH^{b+s-1}(V_P),\\
 H\Gamma_{0*}\beta-\Gamma_{0*}(h\beta)&=
                     (b_{0,P})_*u^*v_*\beta=0,
             &&\beta\in\CH^{b-1}(T_P).
\end{align*}
Here the first extra term pulls back a class of codimension \(b\)
on \(P\). The second vanishes because
\(v_*\beta\in\CH^{b-1-d}(P)=0\).
These formulas are the projection formula on \(T\times B_\nu\times
P\), with respectively the projection forgetting \(B_\nu\) or
forgetting \(T\). The section sends \(v^*\gamma\) to
\(H^s\pr_P^*\gamma\), as the join in \(V\) is cut by the \(s\)
linear equations with generic multiplicity one. It follows that
the two correspondences define inverse-on-the-source maps between
the stated quotient on \(T_P\) and
\(\CH^{b+s}(V_P)/H\CH^{b+s-1}(V_P)\).

On the cone blowup over the strict local base take a closure of a
cycle from \(Y_P\), intersect it with \(V_P\), and reduce modulo
\(H\). Two closures differ by a pushforward from \(V_P\), whose
self-intersection is multiplication by \(-H\). Conversely flat
radial pullback followed by restriction to \(Y_P\) kills the
\(H\)-ideal: the line bundle of the exceptional divisor is the
radial pullback of \(\OO_V(-1)\) and is trivial off the divisor.
The composite in the other direction is the identity by the
exceptional section. These operations are defined on pointed
\'etale models and commute with marked fibre maps on the fixed
product. For \(s=0\) the incidence is diagonal and this radial
calculation suffices.

When \(P\) is a point the pure parameter term is zero. When \(P\)
is a curve it also vanishes on each fibre. Hence every correspondence
on the point groups carries ordinary endpoint differences to such
differences modulo the indicated hyperplane relations, in both
directions. More explicitly the summand in \(A^{b+s}(Y)\) is
the image of \(A^b(T)\) in the point quotient. The regular local
source has \(\CH^j(\Spec R)=0\) for \(j>0\) by Gersten and the
Bloch formula \cite[Ths.~7.1 and~7.5]{Kerz}: at the regular
local ring of each pointed smooth neighbourhood the positive
Gersten cohomology vanishes, and cycles and their relations
commute with the filtered limit. Localization gives \(\CH^j(X)=0\).
For \(d=b=1\) the point summand is
\(\Pic(T)/\Z[\OO_T(1)]\). Its degree-zero image is exactly
\(\Pic^0(T)=J(T)(k)\). Projection onto that image is explicit
using any degree-one \(e\)-th root of \(\OO_T(1)\), as above.
\end{proof}

The pure parameter term is necessary already for \(d=b=s=1\),
\(P=\PP^1\). In the first identity above take
\(\zeta=\pr_P^*[\mathrm{pt}]\). Its vertex term is
\(v^*[\mathrm{pt}]\), which lies outside \(\Z h\) by restriction
to \(\{t_0\}\times P\). Its section is \(H\pr_P^*[\mathrm{pt}]\),
which vanishes on the puncture. At a point the distinction disappears.

There is also a motivic consequence of the transverse identity.
After inverting \(e\) subtract from the diagonal of each hypersurface
the hyperplane projector
\(e^{-1}\sum_{j=0}^{n}H^{n-j}\boxtimes H^j\), with \(n\) its
dimension and its own hyperplane class. Its idempotence follows
from the hyperplane degree \(e\). The transpose of the first join
takes \(H^j\) to \(p_{0*}\xi^j\), which is \(h^{j-s}\) for \(j\ge s\)
and zero otherwise by the projective bundle formula. The same holds
for the second join. Thus projecting the two arrows to the primitive
summands preserves their identity composite there: composing any
intermediate hyperplane projector factors through a hyperplane
class on \(T\), killed by its primitive projector. This splits
the primitive Chow motive of \(T\), with the codimension shift \(s\),
in that of \(V\) over \(\Z[1/e]\). On \(T\) itself, intersection
with \(e h\) is restriction of pushforward into the ambient
projective space, so \(e h\beta\) is a multiple of \(h^b\) for
\(\beta\in\CH^{b-1}(T)\). This explains the relation between the
integral quotient above and the primitive summand with \(e\) inverted.

\begin{corollary}\label{lower}
For \(r+2\le N\le2r+1\), ordinary restriction from a regular
strictly local source can have nontorsion cokernel. This holds over
\(\C\) and, for every prime \(p\), over a suitable algebraically
closed transcendental extension of \(\overline{\mathbb F}_p\).
\end{corollary}
\begin{proof}
Use \(d=2r-N+2,\ s=N-r-2,\ b=d\). The image of
\(h\CH_1(T)\) is supported on any one hyperplane section.
Over \(\C\) take a smooth degree-\((d+2)\) hypersurface over
\(\overline\Q\) and a geometric generic point. If a nonzero
multiple of its difference from a constant point were supported
on that section, specializing the finitely many excess field
parameters, taking a finite transfer to the function field and
spreading would give the Bloch--Srinivas decomposition of a nonzero
multiple of the diagonal \cite[\S1, Prop.~1]{BS}; see Voisin
\cite[Th.~2.1.10, pp.~42--44]{Vdiag}. Besides a constant correspondence the terms are
supported either on a proper closed subset of the source or on the
chosen divisor of the target. On \(H^{d,0}\) both vanish by
resolution and the Hodge bidegree of pushforward from positive
codimension. Adjunction gives \(H^{d,0}\ne0\).

In characteristic \(p\), put \(n=d+2\), and use \(e=n\) if
\(p\nmid n\), or \(e=n+1\) otherwise. Over a finite extension
of \(\mathbb F_p\) take a smooth member of the pencil
\[
 \sum y_i^e+\lambda\Big(\prod y_i\Big)
                       \Big(\sum y_i\Big)^{e-n}.
\]
Miller proved generic invertibility for the full hypersurface family
\cite[introduction, p.~96]{Miller}; Adolphson and Sperber give a
combinatorial proof \cite[\S2]{AS}. In this pencil it follows from the leading
coefficient on \(H^d(\OO_T)\).
In the hypersurface \v Cech basis indexed by positive vectors
\(\sum v_i=e\), the Frobenius matrix takes coefficients of
\(y^{p v_j-v_i}\) in \(F^{p-1}\)
by Katz's projective hypersurface formula \cite[(2.3.7.16)]{KatzHW};
see Huang, Lian, Yau and Yu \cite[Cor.~2.3 and proof]{CR_HLYYLocal}.
Raising the denominator
to its \(p\)-th power and multiplying by \(F^{p-1}\) gives this
formula. For \(e=n\) the top coefficient in \(\lambda\) is \(1\).
For \(e=n+1\), \(v_i=\mathbf1+\mathbf e_i\), and this coefficient
matrix is the identity: the residual exponent after removing
\((\prod y_i)^{p-1}\) is \(p\mathbf e_j-\mathbf e_i\).
The determinant is nonzero and the smooth locus contains \(\lambda=0\).
Both opens meet over a finite extension.

For completeness let \(g=\dim H^d(\OO_T)\), and let \(M_b\)
denote \(H^d(T,W_b\OO_T)\) for the Witt vectors of length \(b\)
over this finite field. The Witt exact sequences give
\(0\to M_{b-1}\xrightarrow{V}M_b\to H^d(\OO_T)\to0\).
Here \(H^{d-1}(\OO_T)=0\) for \(d>1\) by the hypersurface sequence,
and for \(d=1\) constant sections lift. Cohomology above \(d\)
vanishes by induction. Coordinate Frobenius is bijective by
induction, truncation is onto, and \(p=VFR\) shows
\(p M_b=V M_{b-1}\). The length is \(bg\), hence \(M_b\) is free
of rank \(g\) over the truncated Witt ring by Nakayama's lemma
and equality of lengths. Compatible bases and the proper limit
comparison identify \(H^d(W\OO_T)\) with a free Witt lattice
on which Frobenius is invertible. It gives a nonzero slope-zero
part of rational crystalline cohomology by Illusie's smooth-proper
comparison \cite[II, Cor.~3.5, (3.5.3), p.~616]{IllusieW}.
Bloch had the comparison for \(p\ne2,\ \dim T<p\)
\cite[III, Ex.~3.5, p.~263]{BlochW}; Berthelot, Bloch and Esnault
record the smooth formula and develop proper Witt cohomology
\cite[(1.1) and \S2]{CR_BBELocal}.

Take \(k=\overline{\overline{\mathbb F}_p(u)}\), with \(u\) an indeterminate. A relation
supporting a nonzero multiple of the generic-point difference on
a divisor descends to a finite extension of the function field.
Finite transfer, including inseparable degree, and localization
give the same diagonal decomposition as above
\cite[p.~187]{CR_Esnault2003Local}. Over a common finite field of
definition, the target-supported term has slopes at least one by
purity and stratification
\cite[Lemma~2.1, pp.~189--190]{CR_Esnault2003Local}. The term
supported on a proper subset of the source factors rationally
through the degree-\(d\) cohomology of a smooth projective alteration
of that subset \cite[Th.~4.1 and Rem.~4.2]{deJong}: take a
generically finite lift of each component of the correspondence
and divide by its degree. In dimension \(<d\), \(H^d(W_b\OO)=0\)
for every \(b\), so the proper limit and slope comparison give no
slope below one there either. The diagonal is the identity on the
nonzero slope-zero space. This contradiction proves the generic-point
class has infinite order in the required quotient. Differences of
points on the connected smooth \(T\) are ordinary, by taking a
projective curve through both points. Now apply Theorem~\ref{join}.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, constructed the local graph,
its conormal obstruction and the one-line quartic, and proved the
integral projective join identity \({}^t\Gamma_1\Gamma_0=\Delta_T\)
and the lower-range generic-point nontorsion examples in \emph{Grothendieck's local Lefschetz conjectures for algebraic
cycles}, 30 November 2026. Its unpublished \emph{Residue fields,
ordinary restriction and exceptional fibres in the local Lefschetz
problem}, 3 December 2026, included the degree-\(e\) primitive
projector and the dimension-five
prescribed-Jacobian quotients. The earlier join with composite multiplication by the plane degree
already gave an abstract Jacobian summand at the endpoint.
The single-line graph gave a whole
Fermat Jacobian with composite \((-9)^{r-1}\) in a more restricted
range. GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max,
developed the integral boundary via Abel--Jacobi, the two-skew-line
construction, the application to each plane curve, and the simultaneous
integral intersection matrices. GPT-6.2 Astra (OpenAI), in Codex,
at reasoning effort ultra, gave the lower-range two-join retraction
with its pure parameter term and independently checked the integral
Abel--Jacobi boundary, the two-line graph and the prescribed-curve pencil.
The exceptional-section calculation for the punctured cone also
appears in \emph{Kodaira--Spencer cokernels compute nonradial curve
classes on strictly local cones in characteristic zero}; that
paper computes the complementary curve classes by \(K\)-theory.
The graph and Poincar\'e-bundle arguments recur in \emph{Verschiebung kernels of unbounded rank in ordinary
Chow restriction on punctured local schemes}, and a twisted form of the leading-coefficient calculation for
the pencil in \emph{Frobenius lifts exceptional Chow classes and plane cones have unbounded divisor torsion}.
Gemini~4 Neon (Google) at extra high effort proofread the staging build and normalized the bibliography. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}